\documentclass[11pt]{article}
\usepackage[margin=.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Linear color bounds for one-dependent colorings of sparse graphs}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every forest of maximum degree \(d\) admits a one-dependent proper
coloring with \(100d\) colors, invariant under graph isomorphisms
and color permutations and consistent under induced restriction.
Every finite proper pattern has positive probability. On the
\(d\)-regular tree, this matches the order of the known lower bound
for the minimum number of colors under both symmetries. The proof
uses a coordinate recursion for word tensors and a uniform bound
on rooted messages. For fixed bounded outdegree, a separate
absolute expansion gives linear color bounds for sparse graphs
and an exponential-tail finitary construction. We also obtain
prescribed marginals under a local weighted condition and an
absolute-contraction obstruction on hypercubes.
\end{abstract}
\begin{theorem}
For \(d\ge1\) and integer \(q\ge100d\), every finite or countable
forest of maximum degree at most \(d\) has a proper \(q\)-coloring
whose law is a consistent isomorphism-invariant assignment to
forests, is invariant under simultaneous color permutations, and
gives positive probability to each finite proper pattern. Two sets
of vertices at graph distance at least two have independent color
vectors. In particular, for \(d\ge2\), the minimum number \(q_*(d)\)
of colors under these two symmetries on the infinite \(d\)-regular
tree satisfies
\[
  \frac{d^d}{(d-1)^{d-1}}\le q_*(d)\le100d.
\]
\end{theorem}
\section{Local word tensors}
Let \(\mathcal W\) be the words on \([q]\) with no equal successive
letters, including the empty word \(o\); also use \(o\) for its
coordinate vector. On a function of a word let \(Q_c\) evaluate
the function after deleting an initial \(c\), if present.
For \(k\) legs set \(U_c=Q_c^{\otimes k}\) and
\(A_L=|L|^{-1}\sum_{c\in L}U_c\).
If \(m=|L|>k\), the solution of \(A_Lu=o^{\otimes k}\)
is given by the recursion
\begin{equation}\label{eq:rec}
 u(\boldsymbol o)=1,\qquad
 u(W)=-\frac{\sum_{c\in H(W)}u(W/c)}{m-|H(W)|}
 \quad(W\ne\boldsymbol o).
\end{equation}
Here \(H(W)\) consists of the distinct initial letters in \(L\);
\(W/c\) removes the initial \(c\) in every relevant leg. This is
immediate on separating the \(m-|H(W)|\) unchanged terms;
the total word length decreases at each recursive step. In particular
an empty numerator gives zero even when some words are nonempty.

At a vertex of fixed visible color \(x\), use
\(T_x=U_x A_{[q]}^{-1}o^{\otimes k}\), where the inverse notation
denotes the recursion. The mean over \(x\) is \(o^{\otimes k}\).
For an edge, pair the two coordinates using
\(\sum_{w\in\mathcal W}(-1)^{|w|}f(w)g(w)\).
An endpoint tensor is unchanged by the involution toggling
its visible color at the start of its word. Hence, when the two
visible colors agree, the two terms in each pair cancel in an
absolutely convergent contraction.

Write \(b_i=o+e_i\) with \(e_i\) the one-letter coordinate, and
\(f_i(z)=z(o)-z(i)\). Then \(f_iQ_c=1_{\{c\ne i\}}f_i\).
For a set of child legs assigned \(b_i\), let \(F\) be their
combined evaluation by the \(f_i\) and \(D_0\) the set of their
visible colors. If \(L=[q]\setminus D_0\), the identity
\(F A_{[q]}=(|L|/q) A_L F\) holds, the last \(A_L\) acting on the
remaining legs. Thus the tensor after these pairings, for
\(x\notin D_0\), is
\begin{equation}\label{eq:elim}
  F T_x=\frac{q}{|L|} U_x A_L^{-1}o^{\otimes k'},
\end{equation}
where \(k'\) is the number of remaining legs. The formula is a
coordinate identity involving only finite sums in the removed legs.

\section{Uniform message bound}
A message from a rooted subtree to its parent is a function of
the connecting word. For proper colors in that subtree we prove
that once normalized to value \(1\) at \(o\), a message at color
\(i\) is \(b_i+r_i\), with \(r_i(o)=r_i(i)=0\),
\(r_i(iw)=r_i(w)\) for \(w\) not starting with \(i\), and
\begin{equation}\label{eq:tail}
  |r_i(w)|\le(2/q)^{|w|}
    \quad(w\ne o,\ w\text{ not starting with }i).
\end{equation}
The normalization factor will be strictly positive.
Scalar factors from descendants can be restored by multiplication.

Fix \(x\) at the new vertex. Expand each incoming message into its
\(b_i\) and \(r_i\) alternatives, and remove the \(b_i\) legs via
\eqref{eq:elim}. Let \(Y\) be the unnormalized output; the argument
also covers a root with no output leg by taking the empty output.
For an output word \(w\) of length \(n\) not starting in \(x\),
put
\[
 M=(1+4/q)^d,\qquad D=q-d-1,\qquad
 A=\frac{q(M-1)+d}{D}.
\]
All denominators in \eqref{eq:rec} after elimination are at least
\(D\) (the removed colors and the remaining legs total at most
\(d+1\)). We claim that the sum of absolute values of the scalar
expansion terms after eliminating the \(b_i\) legs is at most
\begin{equation}\label{eq:bound}
 \frac{qM}{q-d}\sum_{h\ge n}\binom{h}{n}
       (M/D)^n A^{h-n}
  =P\left(\frac{M}{D(1-A)}\right)^n,\qquad
 P=\frac{qM}{(q-d)(1-A)} .
\end{equation}

Here is the counting justification. An error leg has a nonempty
paid word, with the option of a single free initial copy of its
visible color. Record the times at which its successive paid
letters are removed, including time zero if applicable. The
letters are determined by the chosen removal colors at those
times; the optional free initial letter gives at most two choices
per such leg, absorbed by charging \(4/q\) for each paid letter
instead of \(2/q\). The removal times of the free letters are
determined by the full word and removal sequence, because a
removal acts at every matching initial letter simultaneously.
A leg with no paid letters is not an error leg, so this record
also determines which legs were removed in \eqref{eq:elim}.
At time zero, \(U_x\) fixes the removal color, and the sum over
possible subsets of paid legs costs at most \(M\).
Among the following \(h\) removals the \(n\) output removal times
have at most \(\binom hn\) choices; at these times the removal
color is fixed by \(w\), with paid-leg cost at most \(M\).
At another time with paid removals, the sum over the nonempty
subset of paid legs and the color costs at most \(q(M-1)\).
At a time without paid or output removals, a free initial letter
of a child must be removed, giving at most \(d\) choices of color.
These records determine all the words and the recursive
summand, and allowing impossible records only increases the
bound. The prefactor \(q/|L|\le q/(q-d)\), and the \(h\)
denominators, now give \eqref{eq:bound}.

For \(q\ge100d\), \(M\le e^{.04}<1.041\),
\(D\ge .98q\), and \(A<.053\). Hence \(P<1.12\) and
\(qM/[D(1-A)]<1.13\).
For \(w=o\) the term with no error legs and no removals
is \(q/|L|\ge1\), positive. The sum of absolute values of all
other terms is at most \(P-q/|L|\le P-1\). Thus \(Y(o)>.88\).
Since \((1.12/.88)(1.13)^n\le2^n\) for every integer \(n\ge1\),
dividing the bound \eqref{eq:bound} by \(Y(o)\) proves
\eqref{eq:tail}. The required initial-letter symmetry is that
of \(T_x\). This starts the induction at leaves and proves it
throughout the tree.

\paragraph{Local absolute convergence and re-rooting.}
For these same input messages, the raw sum at the vertex
\emph{before} the \(b_i\) elimination is absolutely convergent.
Indeed, choose each \(b_i\) word to be empty or the singleton \(i\)
and count its singleton as free. There are at most \(2^d\) choices;
at an unforced step with no paid removals, the set of free colors
from the pure and error legs together still has at most \(d\)
elements. The preceding record bound, with the extra factor \(2^d\)
and without the optional prefactor \(q/|L|\), therefore bounds this
absolute sum by a constant times \((1.13/q)^n\). This bound does
not assume that \(x\) differs from every child color. The root
or an outgoing word starting in \(x\) is handled by removing
that initial \(x\) first. In particular, if \(x\) equals a child
color then local pairing cancels, and an improper coloring
can consistently be assigned total weight zero.

To move the root across an edge for a proper coloring, first
compute all messages on the other branches at its two ends.
After this, summing the raw terms of the two endpoints and
the shared word is absolutely convergent: for word length \(n\)
each endpoint's absolute sum is bounded by a constant times
\((1.13/q)^{\max(0,n-1)}\), and there are at most \(q^n\) words.
Fubini for this \emph{local} double contraction shows that the
root can move across the edge without changing the scalar.
No absolute-convergence claim for a single simultaneous
multisum over all edges is needed.

\section{The probability law and dependence}
For a proper coloring let \(Z_G(x)\) be the product of the
positive rooted totals of the components; set it to zero on
improper colorings. Use mass \(q^{-|V|}Z_G(x)\).
To delete a vertex, root its component there and sum over
its \(q\) colors. If a child subtree is already improper,
the two sides are zero. Otherwise the inputs to the root
are independent of its visible color; the local absolute
bound permits their pairing with the averaged root tensor
\(o^{\otimes k}\). Only empty words remain, precisely the
rooted totals of the components after the deletion.
This proves consistency under deletion, normalization by
induction from the empty graph, and isomorphism invariance
by the symmetry of the rules and independence of root choice.
On an induced union with no cross edges the law factorizes,
which proves one-dependence for finite vertex sets.
For countable forests the consistent finite marginals define
a process and the same independence extends to the generated
sigma-fields. A global relabeling of colors preserves every
step, and positivity for finite proper patterns has already
been proved.

\paragraph{Relation to earlier work.}
Holroyd and Liggett, \href{https://arxiv.org/abs/1403.2448}
{\emph{Finitely dependent coloring}}, Proposition~7(ii), give the
displayed lower bound on the regular tree under equal one-point
marginals. Jin's \href{https://github.com/MColbrook/AIM/blob/a153f469ee0ea64e876b2ad97c79d252c19a3e22/research/solutions/583-regular-tree-one-dependent-coloring/paper/main.tex}
{public manuscript}, Theorem~1.1, gives an exponential-in-degree
construction with both symmetries. The word setup used here follows
the \href{https://requirebuzz.github.io/results/one-dependent-coloring/}
{earlier public note on bounded-degree graphs}; the rooted recursion
and estimates above are what yield the linear bound on forests.
The linear bound here is not a bound for arbitrary bounded-degree graphs.

\section{Linear color bounds at bounded outdegree}
A graph has bounded outdegree \(k\) here if some orientation gives
every vertex at most \(k\) outgoing edges; that orientation is
only a counting device. Put \(D_k=16e^4 20^k\).
\begin{theorem}\label{thm:sparse}
For maximum degree \(d\ge1\), outdegree bound \(k\) and \(\lambda\ge0\),
let \(q\ge (4e^{\lambda+1}D_k)^2d\). The conclusions about the
law in Theorem 1 hold for this graph class. The law also has an
isomorphism-equivariant finitary construction from independent
identically distributed vertex labels. Its coding radius satisfies
\[\sup_v\mathbb E e^{\lambda R_v}<\infty.\]
\end{theorem}

\paragraph{Activity representation.}
Fix a proper visible coloring. On an edge with colors \(x,y\)
let an endpoint tensor, as a function of its edge coordinate,
be \(u=u(o)b_x+r\), and the other \(v=v(o)b_y+s\).
They are invariant under toggling the respective first letters.
By bilinearity the signed contraction is
\[
 K(u,v)=f_y(u) f_x(v)+K'(u,v),\qquad
 K'(u,v)=\sum_{w\ne o}(-1)^{|w|}r(w)s(w)-r(y)s(x).
\]
The identity follows by expanding both sides and using \(x\ne y\).
An edge using the first term is dormant; one using \(K'\) is active.
At a vertex the dormant evaluations delete their distinct forbidden
colors by \eqref{eq:elim}. The all-dormant background factor is
\(B_v=q/|L_v^0|\), where \(L_v^0\) excludes all forbidden colors
from neighbors. For any active set, the new vertex prefactor
divided by \(B_v\) is at most one. After dividing by all \(B_v\),
the sum over active edges separates over their vertex-disjoint
connected components. If \(w(S)\) sums the resulting contributions
of components supported on \(S\), the remaining partition function is
\[
 Z_U=\sum_{\mathcal F}\prod_{S\in\mathcal F} w(S),
\]
where \(\mathcal F\) ranges over disjoint supports contained in \(U\).
A support of size one has zero activity. The activity depends on
the induced graph on \(S\) and the colors and adjacencies at its
incident boundary, not on more distant vertices.

\paragraph{Encoding an absolute contribution.}
At an active vertex \(v\) expand the recursion as a sequence of
\(h_v\) removals after the visible-color deletion \(U_x\).
The first letter deleted by \(U_x\), when it is present on a leg,
is free; all remaining word letters are paid. Every error leg has
at least one paid letter because \(r(o)=r(x)=0\).
Write \(H=\sum_v h_v\) and \(s_0=|S|\); each \(h_v\ge1\).
For a common word on an active edge its paid occurrences match
in order. At most one endpoint strips an initial free letter
because the visible colors differ; in that case the corresponding
paid letter on the other side is fixed to that free letter.
There is at least one binary match, since a singleton stripped
word would give zero. In the correction term \(-r(y)s(x)\)
there is one paid letter at each end. Encode these by a binary
relation given by swapping the two fixed distinct labels, and
one unary pin; this is equivalent to fixing both letters.

Make the \(H\) removal events vertices of an auxiliary graph,
putting an edge for each binary match and a mark for each unary
pin. Each event is either joined or pinned, as it removes a paid
letter from at least one leg. Choose a spanning tree \(T\) of the
active component on its original vertices and reserve one
binary match on each tree edge. These reserved matches are a
forest in the auxiliary graph, because their images are distinct
edges of the tree. Extend them to a spanning forest of the
auxiliary graph and retain one pin in each pinned component.
The retained number \(r_0\) of relations and pins has
\(r_0\ge s_0-1\) and \(r_0\ge H/2\): an unpinned component
has at least two events, and a pinned component loses no free
label. Any consistent assignments of labels to events number
at most \(q^{H-r_0}\), because each binary relation is a partial
bijection, with at most one free root label per unpinned component.

For explicit enumeration, there are at most \(5^{ks_0}\) choices
of edge modes inside \(S\): dormant, common word with neither end
stripped or one of the two stripped, or correction. Choose the
reserved tree match incidences in at most
\(\prod_v h_v^{\deg_T(v)}\) ways. For each remaining selected
binary relation choose its tail event incidence using a bitset
of outgoing edge incidences, at cost at most \(2^{kH}\).
Use a second slot list to record the head event incidences of
these relations and the endpoint incidences of any retained unary
pins. There are at most \(2dH\) head-or-pin slots overall;
a slot includes the original edge, the event, and the type
(head or pin). There are
\(\ell=r_0-s_0+1\) selected slots. Pair the selected tail and
head events in order edge by edge. This is unambiguous even
after removing the reserved matches, since restriction preserves
the order. A correction's relation is the known bijection
specified by its mode. This reconstructs all retained constraints.
Finally, given the event colors, record the complete set of
paid times used at the tail of each active edge, using another
\(2^{kH}\) choices. In a common-word mode these colors,
in order, determine the shared word, after prepending the known
tail visible color if the mode strips it; in correction mode
its two words are fixed. Given these words, the simultaneous
deletion rule determines the timing on every remaining leg.
Thus the records bound the number of terms, regardless of
inconsistent records or multiple allowed choices of retained forest
for one term (one such choice per term suffices).

The denominator at each event is at least \(q-d\). With \(q\ge2d\)
the label and denominator factor is at most \(2^Hq^{-r_0}\), and
\[
 q^{-r_0}\le (d/q)^{H/2}d^{-(s_0-1)}d^{-\ell},\qquad
 \sum_{\ell\ge0}\binom{2dH}{\ell}d^{-\ell}\le e^{2H}.
\]
Consequently the absolute sum for fixed \(T,(h_v)\) is at most
\begin{equation}\label{eq:activity}
 5^{ks_0}4^{kH}2^He^{2H}
 (d/q)^{H/2}d^{-(s_0-1)}
 \prod_v h_v^{\deg_T(v)}.
\end{equation}
The unrestricted original word contraction also converges
absolutely: use the same records without tree matches, allow
\(h_v=0\), and use the four possibilities for whether the two
ends strip a letter of a common word. If both strip, the common
first letter is fixed and creates no paid event. An event still
participates in a match or pin. For each fixed \((h_v)\) the
bound is \(4^{|E|}(2e^2 4^k\sqrt{d/q})^H\), by the slot count with
\(\ell=r_0\). For a fixed finite graph the number of count vectors
of total \(H\) grows polynomially, so the displayed series is
summable under the theorem's hypothesis. This argument also covers
improper visible colorings and justifies order changes, pairing
cancellation at a forbidden edge, and finite averaging.

\paragraph{Uniform majorants and positivity.}
Define \(a(S)\) by summing \eqref{eq:activity} over its spanning
trees and count vectors; it is zero for a singleton or disconnected
support. This nonnegative majorant depends only on the underlying
induced graph on \(S\), \(d,k,q\), and not on colors or on other
vertices retained. For a fixed root \(v_0\), order the neighbors
locally for the following count. Rooting and ordering a spanning
tree of \(S\) by those orders gives a plane root tree, with at
most \(\prod_v d^{b_v}/b_v!\) embeddings, where \(b_v\) is the
number of children. The factor \(d^{s_0-1}\) cancels because
\(\sum_v b_v=s_0-1\). At every vertex,
\(h_v^{\deg_T(v)}/b_v!\le h_v e^{h_v}\le e^{2h_v}\).
There are at most \(4^{s_0-1}\) plane trees and, over all sizes,
at most \(2^{H-1}\) positive count vectors of total \(H\).
Hence
\begin{equation}\label{eq:maj}
 \sum_{S\ni v_0}a(S)e^{(\lambda+1)|S|}
 \le\sum_{H\ge2}(D_k e^{\lambda+1}\sqrt{d/q})^H\le1/12 .
\end{equation}
If \(w(S)\) is replaced by a formal variable \(z_S\), the identity
\[
 Z_U/Z_{U-v}=1+\sum_{S\subseteq U:\,v\in S}
                    z_S Z_{U\setminus S}/Z_{U-v}
\]
holds. Evaluated at the original activities, induction gives
\(|Z_U/Z_{U-v}-1|\le1/12\): the last ratio is at most
\(2^{|S|-1}\) in absolute value by telescoping smaller ratios.
All ratios are positive starting at the empty graph. The
positive dormant background and the averaged tensor identity
then yield the law, normalization, induced consistency,
one-dependence and symmetry just as in Theorem 1.

\section{Finitary sampling}
For clarity we construct a sampler, not merely an existence
argument based on closeness of local conditional probabilities.
Let \(\mu=\lambda+1/2\). Give a formal power series the absolute
coefficient norm obtained by assigning \(|z_S|=a(S)e^{\mu|S|}\).
The norm is submultiplicative. In this norm, inductively
\(\|\log Z_U-\log Z_{U-v}\|<1/2\): telescope the ratio
\(Z_{U\setminus S}/Z_{U-v}\) into the exponential of at most
\(|S|-1\) previous log ratios. The perturbation of
\(Z_U/Z_{U-v}\) from one has norm at most
\(\sum_{S\ni v}a(S)e^{\mu|S|+(|S|-1)/2}\le1/12\),
and the power series of \(\log(1+x)\) gives the claim.
The coefficient of a log monomial depends only on its list
of supports and their intersections; indeed set other variables
to zero. It vanishes if the overlap graph on those supports
is disconnected, by multiplicativity of the partition function.

Fix a vertex \(v\) and a coloring of earlier vertices \(F\).
For an available color \(c\), the conditional mass is
\[
 p(c)=g(c)\exp\big(\log Z_{F+v}-\log Z_F\big),
 \qquad 1/q\le g(c)\le G:=2^{d+1}/q .
\]
Here \(g\) is the dormant background ratio times \(1/q\)
and is determined within distance two: adding \(v\) can only
shrink the lists of earlier neighbors, each by at most one
color. Only log monomials whose union meets \(N[v]\) survive
the difference, since other activities do not change.
The absolute sum of those monomials in either log, in the
weighted norm, is at most \((d+1)/2\), by telescoping removal
of \(N[v]\) and taking precisely the monomials that touch it.
Thus \(p(c)\ge b=e^{-(d+1)}/q\).

Use a common \emph{structure-only} catalogue for both logs by
allowing all supports in the full graph, setting absent support
activities to zero. The entries for the log difference are the
connected anchored monomials, with separate plus and minus copies;
their coefficients and weights depend only on the catalogue and
the \(a(S)\), not on the set or colors of earlier vertices.
Exponentiating gives a catalogue of finite ordered lists of
these entries, including the empty list, with the usual inverse
factorial. If \(\alpha\) is such a term and \(n(\alpha)\) its total
support size with repetition, an envelope \(b_\alpha\) is \(G\)
times its absolute formal coefficient times the product of
all its \(a(S)\) with repetition. The bound above applies to the
catalogue on the full graph, first for finite restrictions and
then by increasing limits. It gives
\[
 \sum_\alpha b_\alpha e^{\mu n(\alpha)}\le Ge^{d+1}.
\]
For fixed size \(n\) there are only finitely many catalogue
entries, all inside distance \(n+2\) of \(v\). Evaluating one term
requires only the colors of its support and the incident boundary,
at most \((d+1)n\) vertices, and the background in distance two.
Its local numerical value is determined by convergent series
with geometric tail bounds coming from the absolute estimates.
No color information is used to enumerate the catalogue or
choose the term.

Let \(p_N\) be the exact conditional distribution retaining only
earlier vertices within distance \(N\), and write
\(p-p_N=\sum_\alpha\Delta_\alpha\) using the same catalogue.
The available colors are the same for \(N\ge2\).
If \(n(\alpha)+2\le N\) the term difference vanishes, by locality.
Center each difference by subtracting its average over the
available colors to obtain \(\widehat\Delta_\alpha\) with zero
color sum. Their sum is still \(p-p_N\), and
\(|\widehat\Delta_\alpha(c)|\le4b_\alpha\).
Set \(B_n=4Ge^{d+1}e^{-\mu n}\) and choose a fixed \(N\ge2\)
so that \(B=\sum_{n>N-2}B_n<b\). Sample \(n\) with probability
\(B_n/B\), and then \(\alpha\) of that size with probabilities
\(4b_\alpha/B_n\), leaving a remainder for a null draw.
On a null draw sample \(p_N\); otherwise sample
\[
 p_N+\frac{B}{4b_\alpha}\widehat\Delta_\alpha .
\]
This is nonnegative by the uniform lower bound, has total one,
and averages to \(p\), by construction. Each of the finitely
many real-valued probabilities in a given call can equivalently
be evaluated until a fresh continuous uniform threshold is
resolved; equalities have probability zero and this evaluation
does not inspect additional vertices.

Assign independent continuous priority labels, separate independent
tie-order labels, and separate independent sampling seeds at each
vertex. Conditionally on all tie-order labels and the graph, all
term selections use only their independent per-vertex seeds;
they are independent of the priorities. The possible requested
candidate vertices \(Q_v\) are in \(B_N(v)\) plus the selected
term's support and its boundary. Before querying a color, only
its priority needs inspection, and the recursion follows strictly
decreasing priority. Let \(D_v\) be the radius needed to inspect
the structure and candidate priorities. With \(n+2\) as a bound
for the selected term and fixed \(N\), the geometric law of
\(n\) and \(\mu>\lambda\) give finite uniform conditional bounds
\(C\) for \(\mathbb E e^{\lambda D_v}\) and \(K\) for
\(\mathbb E\sum_{u\in Q_v}e^{\lambda\,\mathrm{dist}(u,v)}\).
A path of \(j\) distinct vertices beyond its start is decreasing
with probability \(1/(j+1)!\). Repetitions cannot decrease.
The expected sum over all decreasing paths of the exponential
of the total jump length plus the last inspection radius is
therefore at most \(C\sum_{j\ge0}K^j/(j+1)!\), by conditional
independence of different vertices' choices along a simple path.
At \(\lambda=0\) this also proves finite exploration almost
surely. The same sum for \(\lambda>0\) bounds
\(\mathbb E e^{\lambda R_v}\). Finite graph sampling has the
desired law by the ordinary conditional chain rule. Finite
induced exhaustions agree for each fixed vertex eventually
almost surely, because its exploration is finite and all
accepted inspections are local. Induced consistency therefore
identifies the resulting infinite law. The tie-order labels
ensure the construction is equivariant without using any
chosen orientation.

\section{Nonuniform marginals and partial correspondence constraints}
\begin{theorem}\label{thm:weighted}
Suppose vertices have finite color sets with positive marginal
weights \(p_v(c)\). On edge \(e=uv\) the forbidden pairs form a
partial matching between the two color sets. Let \(b_e\) be the
maximum of either marginal over the matched pairs, zero for an
empty matching, and set \(\eta=\sup_v\sum_{e\ni v}b_e\).
If an orientation has outdegree at most \(k\), and
\(\eta\le(4e^{\lambda+1}D_k)^{-2}\), there is an
induced-consistent one-dependent law satisfying all constraints
with the prescribed marginals. It is equivariant under
isomorphisms of the weighted constraint data. If maximum degree
is bounded it has the finitary construction and exponential
moment of Theorem~\ref{thm:sparse}. No bounded maximum degree
is needed for the assertion about the law alone.
\end{theorem}

Assign the pairs of an edge a common alphabet, so each endpoint
color acts on that leg by its matched letter, or by the identity
if unmatched. The visible \(b_i\) at an unmatched endpoint is
just \(o\), and its forbidden-color evaluation is evaluation
at \(o\). With this convention the activity decomposition is
unchanged, omitting a cross correction term if either named
letter is absent; in the common-word term an unmatched endpoint
never strips a free letter. On each finite graph replace
\(A_{[q]}\) by \(\sum_cp_v(c)U_{v,c}\). After dormant removal, if
\(D_0\) is the set of excluded colors and \(J\) the set of distinct
remaining initial colors available for a removal, the coefficient
for removing \(a\in J\) is
\(-p_v(a)/(1-p_v(D_0)-p_v(J))\).
The denominator is at least \(1-\eta\): assign each distinct
dormant forbidden color to a dormant edge yielding it and each
distinct \(a\in J\) to an active leg on which it is a first letter.
These representatives use different legs and each weight is
bounded by the corresponding \(b_e\). The dormant prefactor
is \(1/p_v(L_v)\), whose ratio to the all-dormant prefactor
is again at most one. These formulas include the zero-leg case.

Use the same auxiliary forest encoding as in the uniform case.
In an unpinned component choose a root event; its color weights
sum to at most one. Every other event color is then determined
by its parent's color via a partial matching on a recorded edge,
and its weight is at most that edge's \(b_e\). In a pinned
component use its pin as root; the root's fixed participating
label similarly weighs at most \(b_e\). For the artificial
correction relation, the known two participating endpoint colors
define a singleton bijection, so the same argument applies.
Thus the sum of the products of event weights is at most
\(\prod_{\text{retained}}b_e\). For \(\eta>0\), write
\(t_e=b_e/\eta\), so \(\sum_{e\ni v}t_e\le1\).
The last product is bounded by
\(\eta^{H/2}\prod_{\text{retained}}t_e\).
Use the factor \(t_e\) for each extra retained relation or pin
on its head-or-pin slot. Summing over these slots, no fixed
cardinality restriction is needed, and the resulting factor
is bounded by
\[
  \prod_{v}\prod_{e\ni v}(1+t_e)^{2h_v}\le e^{2H}.
\]
For the reserved spanning-tree matches retain their factors
\(t_e\) on their tree edges. When assigning the \(b_v\) children
of a vertex their total product weight is at most
\(1/b_v!\) by expanding the \(b_v\)-th power of the incident
weight sum and keeping distinct neighbors. This replaces the
embedding bound of the uniform proof. All other factors are
unchanged, including \((1-\eta)^{-H}\le2^H\).
This gives \eqref{eq:maj} with \(d/q\) replaced by \(\eta\).
For explicit structure-only envelopes on \(S\), use the
corresponding pre-embedding bound with \(e^{2H}\) and the exact
tree-edge product \(\prod_{e\in T}t_e\); it depends only on
the edge-weight data of \(S\) and the global bound \(\eta\).
The unrestricted raw sum is bounded in the same way without
tree factors, so all operations on every finite graph are
justified. If \(\eta=0\), independent sampling works.
Positive proper weights and consistency follow as before, with
the color average weighted by \(p_v\), and in particular the
single-vertex law is exactly \(p_v\). A countable graph, even
with infinite degrees, uses only these consistent finite laws
for the existence assertion.

For the finitary construction work instead with the conditional
density \(p(c)/p_v(c)\) on available colors. Its background is
at least one and at most \(G=2^{d+1}\), since adding a neighbor
removes mass at most \(\eta\) and all retained lists have mass
at least \(1-\eta\ge1/2\). The log envelopes are unchanged.
Center each density difference with respect to the restriction
of \(p_v\) normalized on the available set, so corrected densities
remain normalized against \(p_v\). Their uniform lower bound is
\(e^{-(d+1)}\), and the same one-term draw works with this
lower bound and \(G\). Multiplying the chosen density by \(p_v\)
gives the actual conditional law. The locality, tail bounds and
priority argument only require bounded maximum degree.

\section{A limitation of absolute word contraction}
The following result concerns the tensor representation, not
a lower bound on the number of colors of the hypercube.
\begin{theorem}\label{thm:obstruction}
Let \(q>d\ge2\), \(q\ge6\), and color the two bipartition classes
of the \(d\)-dimensional hypercube with distinct visible colors.
The original word contraction fails to be absolutely summable if
\[
 (q-2)(q-1)^3\le (2^d-2)/3^{d/2}.
\]
In particular it fails for any fixed polynomial upper bound on \(q\)
as \(d\) grows, subject to \(q>d\).
\end{theorem}
Choose four letters \(a,b,z,t\) disjoint from the visible colors.
Let \(u=A_{[q]}^{-1}o^{\otimes d}\). Prepending \(zt\) and then
\(a\) to all legs of a tuple \(W\) whose initial letters are empty
or in \(\{a,b,z\}\) yields a tuple \(W''\) with
\(|u(W'')|=|u(W)|/(q-1)^3\): remove the three uniform fronts.
For a nonempty proper subset \(J\) of the legs, prepend instead
\(bazt\) on \(J\) and \(azt\) on its complement, giving \(P_J\).
Let \(Q_J\) omit the complement's first \(a\).
Then \((q-2)u(P_J)+u(W'')+u(Q_J)=0\) by \eqref{eq:rec}.
The triangle inequality gives
\[
 |u(P_J)|+|u(Q_J)|\ge |u(W)|/[(q-2)(q-1)^3].
\]
The blocks \(bazt,azt,zt\) are prefix free. Across different
\(J\) these two types of tuples have no duplicates,
and the previous tuple is recoverable by stripping one block.
The set \(\mathcal W_n\) of \(n\)-block words therefore has
size \(3^n\), and induction gives
\[
 \sum_{W\in\mathcal W_n^d}|u(W)|
 \ge \left(\frac{2^d-2}{(q-2)(q-1)^3}\right)^n.
\]
On these words \(T_x=u\) for either visible color.
Put independent uniform \(\mathcal W_n\)-words on all edges,
and take \(f=|u|\) at a vertex applied to its incident edge
words in coordinate order. For a \(j\)-dimensional coordinate
subcube, let \(F_j\) be the expectation of the product of
\(f\) over its vertices, with all incident variables present.
Bisect the next subcube and condition on edges crossing the cut.
The two conditional factors are independent and have identical
conditional means by reflection in the new coordinate. Jensen
gives \(F_{j+1}\ge F_j^2\). Thus \(F_d\ge(\mathbb E f)^{2^d}\),
and multiplying by \(3^{n d2^{d-1}}\) gives the following lower
bound on the absolute sum restricted to \(\mathcal W_n\):
\[
 \left(
 \frac{2^d-2}{3^{d/2}(q-2)(q-1)^3}
 \right)^{n2^d}.
\]
It is at least one under the hypothesis. Distinct \(n\) give
disjoint word sets and so force divergence.

\paragraph{The obstruction is representation-specific.}
For \(q=d^2\) and all sufficiently large \(d\), permit one blank
color to repeat across edges while forbidding equal ordinary
colors. There is a one-dependent law with uniform marginals on
every graph of degree at most \(d\). Nevertheless the original
word contraction diverges for the all-blank visible pattern on
the hypercube, by the same amplification using four ordinary
letters: the blank acts as the identity and does not change
the recursion denominators on these words.

For existence let \(p=1-q^{-1/(q-1)}\le1/(4d)\) for large \(d\).
For a finite induced vertex set use
\(I(U)=\sum_{J\subseteq U\ {\rm independent}}(-p)^{|J|}\).
The deletion recursion
\(I(U)=I(U-v)-pI(U\setminus N[v])\), induction and
\((1-1/(2d))^{-d}\le2\) show \(I(U)/I(U-v)\ge1-1/(2d)\).
M\"obius inversion of joint occupancy probabilities
\(p^{|J|}1_{\{J\text{ independent}\}}\) then gives nonnegative
point masses: for an independent \(J\), its exact-set probability
is \(p^{|J|}I(U\setminus N[J])\); other masses are zero.
The moments give normalization, induced consistency and
one-dependence. Take \(q-1\) independent copies, one for each
ordinary color, and choose uniformly from the occupied colors
at a vertex using independent local randomness, or output blank
if none is occupied. Each ordinary color has independent support
in the graph-theoretic sense of no adjacent occupants.
The blank probability is \((1-p)^{q-1}=1/q\) and by symmetry all
ordinary marginals are \(1/q\). This does not give a proper
coloring when blanks also have to differ.

\par\medskip\noindent AI tools used: ChatGPT
\end{document}